\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in,top=.96in,bottom=.94in,headheight=14pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{xcolor,fancyhdr}
\usepackage[hypertexnames=false]{hyperref}
\definecolor{ink}{HTML}{152638}
\definecolor{sea}{HTML}{005D59}
\definecolor{lightink}{HTML}{455C68}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={How well can projective measurements discriminate quantum states?},pdfauthor={Ryan Werner Bastek}}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\I}{\mathbb I}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\op}[1]{\lVert #1\rVert_{\rm op}}
\newcommand{\nuc}[1]{\lVert #1\rVert_*}
\newcommand{\fn}[1]{\lVert #1\rVert_{\rm F}}

\newcommand{\pa}[1]{\par\medskip\noindent{\bfseries\color{sea}#1.}\enspace}
\newcommand{\secx}[1]{\clearpage\section{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newtheoremstyle{statement}{8pt}{6pt}{\itshape}{}{\bfseries\color{sea}}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\begin{document}
\color{ink}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries How well can projective measurements\\[4pt] discriminate quantum states?\par}
\vspace{8pt}
{\large Ryan Werner Bastek}\par
{\small\href{https://orcid.org/0009-0006-1988-7715}{ORCID 0009-0006-1988-7715}\quad $\cdot$\quad January 4, 2027}
\end{center}

\begin{abstract}
For a finite ensemble of quantum states, how much guessing probability can be lost by using a projective measurement on the original system? We show that a projective measurement always attains at least $22801/32805\approx 69.50\%$ of the optimal minimum-error success probability. Conversely, some ensembles of $d^2$ equiprobable pure states in dimension $d$ admit a fraction of at most $64/(9\pi^2)+o(1)\approx72.05\%$. The lower bound uses a sample of $d$ directions from an optimal measurement, weighted by a regularized determinant and orthogonalized by polar decomposition. The converse uses Gaussian signal vectors. The upper endpoint is sharp within the class of equiprobable pure states whose projectors can be weighted to sum to the identity. We also prove a guarantee of $9/11$ in dimension three and bound individual effects.
\end{abstract}
\section{The worst loss from restricting the measurement}
An ensemble consists of states $\rho_i$ on $\C^d$ with prior probabilities $p_i$. A receiver gets one state and reports one label. For $A_i=p_i\rho_i$ write
\[
 P(A)=\max_{\substack{M_i\succeq0\\\sum M_i=\I}}\sum_i\tr(A_iM_i),\qquad
 R(A)=\max_{\substack{Q_i=Q_i^*=Q_i^2\\\sum Q_i=\I}}\sum_i\tr(A_iQ_i).
\]
The first optimization allows all positive operator-valued measures (POVMs). The second allows orthogonal projections of any rank, including zero, on the same space. Randomization or classical processing cannot increase $R$ since deterministic relabeling suffices and just merges projections. Allowing a larger space would remove the restriction.

\begin{thm}\label{th:main}
Let $\eta_d$ be the infimum of $R(A)/P(A)$ over all finite ensembles on $\C^d$. Then
\begin{equation}
 \eta_d\ge 5\left(\frac{151}{405}+\frac{1}{60d}\right)^2,\qquad
 \limsup_{d\to\infty}\eta_d\le\frac{64}{9\pi^2}.\label{eq:main}
\end{equation}
The asymptotic upper bound can be witnessed by $d^2$ equiprobable pure states.
\end{thm}
\noindent In particular, the best dimension-independent fraction $\eta_*=\inf_d\eta_d$ satisfies
\[
 \boxed{\displaystyle 0.695046\ldots=\frac{22801}{32805}
 \le \eta_*\le\frac{64}{9\pi^2}=0.720506\ldots .}
\]
Section~\ref{sec:flat} gives an exact constant when a scalar dual optimum exists.

Kotowski and Oszmaniec obtained $R\ge P/50$ from simulation under a prescribed depolarizing channel \cite[Prop.~1, Eq.~(4) in the preprint]{ko}. We allow the projective strategy to depend on the ensemble. Section~\ref{sec:comparison} compares the two guarantees.

\secx{From an optimal measurement to an orthonormal basis}
We may scale all $A_i$ by the same positive number. Thus we can also work with arbitrary positive semidefinite payoffs, with at least one nonzero. By the standard discrimination dual \cite{eldar},
\[
 P(A)=\min\{\tr Y:Y=Y^*,\ Y\succeq A_i\text{ for all }i\}.
\]
Indeed $Y$ is the multiplier for completeness and both problems are strictly feasible. Choose primal and dual optima. Spectrally refine the effects into $r_j u_j u_j^*$ with $r_j>0$, $\|u_j\|=1$, and let $\ell(j)$ be the original label. Complementarity gives
\begin{equation}
 \sum_j r_j u_j u_j^*=\I,\qquad A_{\ell(j)}u_j=Yu_j .\label{eq:comp}
\end{equation}
This follows since $\sum_j r_j u_j^*(Y-A_{\ell(j)})u_j=0$ and each term is nonnegative.

\pa{Sampling and orthogonalization}
Sample $d$ indices independently with probabilities $r_j/d$. Write $U=[v_1,\ldots,v_d]$ for the sampled unit vectors and $i_m$ for the label of $v_m$. Put $X_m=v_m v_m^*$ and $G=UU^*=\sum_m X_m$. Each $X_m$ has mean $\I/d$. We reweight this product law by
\begin{equation}
 \E_s F=\frac{\E[F\det(\I+sG)]}{Z(s)},\qquad Z(s)=\E\det(\I+sG),\quad s>0.\label{eq:tilt}
\end{equation}
The determinant favors sets of directions that span more volume. Repetitions and singular samples remain admissible. This reweighting changes the joint law but preserves each one-point marginal, as proved below. For background on regularized volume sampling see \cite{reg}.

Take a polar decomposition $U=\sqrt{G}\,Q$ with $Q$ unitary, extending the partial isometry if necessary. Measure in its columns $q_m$ and report $i_m$, merging repeated labels. By \eqref{eq:comp} and Cauchy--Schwarz applied to the vectors $A_{i_m}^{1/2}q_m$ and $A_{i_m}^{1/2}v_m$,
\begin{align}
 (\tr Y\sqrt G)^2
 &=\left|\sum_m q_m^* A_{i_m}v_m\right|^2
 \le\left(\sum_m q_m^* A_{i_m}q_m\right)\left(\sum_m v_m^*Yv_m\right)
 \le R(A)\tr(YG).\label{eq:cs}
\end{align}
No division by a possibly vanishing sample payoff is needed.

\pa{Relation to earlier rounding methods}
Naor, Regev and Vidick \cite[Fig.~1]{nrv} use polar factors in rounding a semidefinite relaxation of a bilinear optimization over two unitaries. Here the input is a single optimal POVM. We sample labeled directions with determinant weights and use one unitary to predict their labels. Complementarity in \eqref{eq:comp} connects this choice directly to the discrimination payoff.

\begin{lem}\label{lem:mom}
For the law in \eqref{eq:tilt}, set $a=sZ'(s)/(dZ(s))$ and $\delta_s=s^2Z''(s)/(d^2(d+1)Z(s))$. Then
\begin{equation}
 \E_sG=\I,\quad \E_sG^2\preceq (2-1/d-\delta_s)\I,\quad
 \E_s[G(\I+sG)^{-1}]=\frac{a}{s}\I,\quad a\ge s(1-a)^2 .\label{eq:mom}
\end{equation}
\end{lem}
\noindent Consequently, if $\E_s\sqrt G\succeq b\I$ with $b>0$, averaging \eqref{eq:cs} and using Jensen's inequality gives $b^2P(A)^2\le(\tr Y\E_s\sqrt G)^2\le R(A)P(A)$. The task is to bound this matrix average uniformly over the original measurement. Isotropy alone does not make the law invariant under rotations.

\secx{The determinant calculation}
\begin{proof}[Proof of Lemma~\ref{lem:mom}]
Write $(m)_j=m(m-1)\cdots(m-j+1)$, with $(m)_0=1$. Expanding the determinant by column subsets $S$ gives
\[
 \det(\I+sG)=\sum_{S\subseteq[d]}s^{|S|}\det(U_S^*U_S),\qquad
 Z(s)=\sum_{j=0}^d\binom dj (d)_j(s/d)^j.
\]
Given $h$ linearly independent columns, the mean squared residual of the next is $(d-h)/d$ by isotropy. Multiplying gives the mean squared volume, since a dependent prefix has zero volume. Fixing the first unit vector leaves this calculation unchanged, so $\E_sG=\I$.

\pa{Two sampled directions}
Choose a subset with probability equal to its expected term divided by $Z$ and let $J$ be its size. The case $d=1$ is immediate. Assume $d\ge2$. The probability of including both positions 1 and 2 is $p=\E[J(J-1)]/[d(d-1)]$. Conditional on $A=X_1,B=X_2$, a subset containing both starts with squared volume $1-\tr(AB)$, of mean $1-1/d$. Other terms have constant conditional means. Thus the density of $(A,B)$ relative to the independent law is $1-p+p(1-\tr(AB))/(1-1/d)$.

Put $M=\E[A\otimes A]$ under the original law and let $\Pi$ project onto the symmetric tensors. Then $M\Pi=M$, $\tr_2 M=\I/d$ and $\tr_2\Pi=(d+1)\I/2$, with unnormalized partial trace. Hence
\[
 \E[AB\tr(AB)]=\tr_2(M^2)
 =\tr_2\!\left[\left(M-\frac{2\Pi}{d(d+1)}\right)^2\right]
 +\frac{2\I}{d^2(d+1)}\succeq\frac{2\I}{d^2(d+1)}.
\]
Using $\E AB=\I/d^2$ and summing the ordered pairs gives
\[
 \E_sG^2=\I+d(d-1)\E_s AB
 \preceq\left[(1-p)(2-1/d)+p\,\frac{2d}{d+1}\right]\I .
\]
Twice differentiating $Z$ gives $p(d-1)/(d(d+1))=\delta_s$, as required.

\pa{Resolvent}
For a unit vector $z$, $z^*\operatorname{adj}(\I+sG)z$ is the determinant of the compression to $z^\perp$. The projected samples have second moment $\I_{d-1}/d$. The same volume calculation now gives mean Gram determinant $(d-1)_j/d^j$, independent of $z$. Thus $\E_s(\I+sG)^{-1}$ is scalar. Differentiating $Z$ gives $\tr\E_s[G(\I+sG)^{-1}]=Z'/Z$, proving the stated identity.

For $w_j$ the $j$th term of $Z$, $\Pr(J=j)=w_j/Z$. Since $(j+1)w_{j+1}=s(d-j)^2w_j/d$, we have $a=\E J/d=s\E(1-J/d)^2\ge s(1-a)^2$.
\end{proof}

\pa{Proof of the lower bound}
Take $s=6$, so $a\ge2/3$. For $x\ge0$,
\[
 \sqrt x\ \ge\ \sqrt5\left(\frac{121x}{72(1+6x)}+\frac{79x}{360}-\frac{x^2}{60}\right).
\]
With $x=5t^2$, $t\ge0$, the difference equals $\sqrt5\,t(t+2)(5t^2-5t+1)^2/[2(1+30t^2)]$. Apply the inequality spectrally to $G$ and use \eqref{eq:mom}. This gives
\[
 \E_6\sqrt G\succeq\sqrt5\left(\frac{121a}{432}+\frac{79}{360}-\frac{2-1/d-\delta_6}{60}\right)\I
 \succeq\sqrt5\left(\frac{151}{405}+\frac1{60d}\right)\I .
\]
As after Lemma~\ref{lem:mom}, this gives \eqref{eq:main}. Section~\ref{sec:comparison} retains $a$ and $\delta_6$ in the first bound.

\secx{A family that limits the universal guarantee}
Montanaro \cite[Thm.~4.5]{mont} obtained the same $64/(9\pi^2)$ as an asymptotic lower bound on the expected success of the pretty good measurement for $d$ random states in dimension $d$. Here $d^2$ states compete for $d$ orthogonal directions. We need an upper bound uniform over the selected labels and weights, relative to the unrestricted optimum.

\begin{proof}[Proof of the upper bound in Theorem~\ref{th:main}]
Take $m=d^2$ independent complex Gaussian vectors $g_i$ with independent circular entries of mean zero and variance $1/d$. Set $A_i=g_i g_i^*$ and $S=\sum_i A_i$. These are pure-state payoffs with priors $\|g_i\|^2/\tr S$ after a common normalization. We keep the unnormalized scores.

\pa{General measurements}
With probability tending to one, $\|S/d-\I\|_{\rm op}=o(1)$. Indeed for fixed unit $x$, $x^*Sx/d$ is the mean of $d^2$ independent exponential variables of mean one. The exponential moment bound at deviation $d^{-1/4}$ gives a tail $2\exp(-c d^{3/2})$ for an absolute $c>0$. A $1/4$-net of the unit sphere has at most $9^{2d}$ points. For a Hermitian matrix, its norm is at most twice the maximal absolute quadratic form on this net, by approximating an extremal unit vector. The effects $A_i/\op S$ sum to at most $\I$. Assign any residual to one label. Then
\[
 P(A)\ge\frac{\sum_i\|g_i\|^4}{\op S}
 \ge\frac{(\tr S)^2}{m\op S}=(1-o(1))d.
\]

\pa{Projective measurements}
In each nonzero projection retain one direction along its projected signal, arbitrary if zero. This preserves its payoff. Complete to an orthonormal basis with unused labels. Thus it suffices to consider $d$ distinct indices $J$ and the matrix $B_J$ of their columns. Duality of the Euclidean norm, followed by maximization over unitaries, gives
\[
 \sqrt{R(A)}
 =\max_{J,Q\ {\rm unitary}}\|\diag(Q^* B_J)\|_2
 =\max_{J,\,\|w\|_2=1}\nuc{B_J\diag(w)} .
\]
Here the first $\diag$ extracts a vector and the second forms a diagonal matrix. For fixed $J,w$ the expectation of the last norm is symmetric and concave in $(|w_i|^2)$, since the norm is $\tr\sqrt{\sum_i |w_i|^2 g_{J_i} g_{J_i}^*}$. Averaging permutations shows the maximum expectation occurs at uniform weights. The square Gaussian singular-value law \cite[Sec.~4]{bks} therefore bounds the expectation by
\[
 \frac{\E\nuc{B_J}}{\sqrt d}
 =\left(\int_0^4\frac{\sqrt{4-x}}{2\pi}\,dx+o(1)\right)\sqrt d
 =\left(\frac8{3\pi}+o(1)\right)\sqrt d .
\]

\pa{Uniformity}
For fixed $w$ the function of $B_J$ is $1$-Lipschitz in Frobenius norm since $\nuc{D\diag(w)}\le\fn D\|w\|_2$. Gaussian concentration with real coordinate variance $1/(2d)$ gives an upper tail $\exp(-c' d^{3/2})$ at deviation $d^{1/4}$. There are at most $m^d$ choices of $J$ and $(1+2d^{1/4})^{2d}$ points in a $d^{-1/4}$-net for $w$. A union bound applies. By homogeneity and the triangle inequality, passing to all $w$ costs a factor at most $(1-d^{-1/4})^{-1}$. Hence $R(A)\le(64/(9\pi^2)+o(1))d$ with probability tending to one. Combining the two events proves the claim.

The same conclusion holds with uniform priors. Each $\|g_i\|^2$ is the mean of $d$ exponential variables, so a union bound over $d^2$ labels shows that all lie in $[1-d^{-1/4},1+d^{-1/4}]$ with probability tending to one. Replacing every $A_i$ by $A_i/\|g_i\|^2$ changes both optima by factors $1+o(1)$. A common scaling by $1/d^2$ then gives the desired ensemble.
\end{proof}

\secx{An exact constant for a class of ensembles}\label{sec:flat}
\begin{thm}\label{th:flat}
If an optimal dual $Y$ is a multiple of the identity, then $R/P\ge64/(9\pi^2)$. This is sharp over all dimensions even for equiprobable pure states $u_i$ admitting weights $r_i\ge0$ with $\sum_i r_i u_i u_i^*=\I$.
\end{thm}
\noindent For such an equiprobable ensemble, use unnormalized payoffs $A_i=u_i u_i^*$. The measurement $(r_i A_i)$ and the dual matrix $\I$ both give $d$. Thus every ensemble of the indicated type satisfies the scalar hypothesis. The constant is an infimum over dimensions.
\begin{proof}
Under the original independent law of Section~2, change density to $f=\det G/\E\det G$ and call the new law $\nu$. For a subset $S$ of $j$ column positions the volume calculation in Section~3 gives the conditional density
\[
 f_S=\E[f\mid(v_i)_{i\in S}]
 =\frac{\det(U_S^*U_S)}{(d)_j/d^j}.
\]
Indeed each further direction contributes its mean squared residual, and $\E\det G=d!/d^d$. By the same determinant expansion, $\det(\I+sG)/Z(s)=\sum_S q_S f_S$, with $q_S=(d)_j(s/d)^j/Z(s)$. These are deterministic weights summing to one. Under $\nu$ the columns are linearly independent, so each $f_S$ is positive almost surely. Concavity of the logarithm yields
\[
 \E_\nu\log\det(\I+sG)-\log Z(s)
 \ge\sum_S q_S\E_\nu\log f_S=\sum_S q_S\E[f_S\log f_S]\ge0 ,
\]
with $0\log0=0$ and the last inequality by convexity and $\E f_S=1$.

Let $b(s)\in[0,1]$ solve $b=s(1-b)^2$. Lemma~\ref{lem:mom} gives $a(s)\ge b(s)$. Integrate the log bound using $\sqrt x=(2\pi)^{-1}\int_0^\infty\log(1+sx)s^{-3/2}\,ds$ for $x\ge0$, obtained by integration by parts. Integrating $\log Z(s)$ by parts as well gives
\[
 \frac1d\E_\nu\tr\sqrt G
 \ge\frac1\pi\int_0^\infty a(s)s^{-3/2}\,ds
 \ge\frac1\pi\int_0^1\frac{1+b}{\sqrt b}\,db=\frac8{3\pi}.
\]
The boundary terms vanish since $Z(0)=1$ and $Z$ is polynomial. The substitution is $s=b/(1-b)^2$. For $Y$ scalar, $\tr G=d$ makes \eqref{eq:cs} especially simple. It gives $R/P\ge(\tr\sqrt G/d)^2$ for each sample. At least one attains the mean trace or better.

For sharpness use the vectors $g_i$ of Section~4 and again write $S=\sum_i g_i g_i^*$. Set $h_i=(S/d)^{-1/2}g_i$ and $u_i=h_i/\|h_i\|$. Then $\sum_i(\|h_i\|^2/d)u_i u_i^*=\I$. For unnormalized payoffs $u_i u_i^*$ these effects and $Y=\I$ attain $P=d$. On the events proved in Section~4, $\max_i\|u_i-g_i\|=o(1)$. For each selection and unit weight vector $w$, the change in the nuclear norm is at most $\sum_j |w_j|\max_i\|u_i-g_i\|=o(\sqrt d)$. Thus $R\le(64/(9\pi^2)+o(1))d$ after normalization of the vectors. This proves sharpness.
\end{proof}
\noindent The determinant argument controls the trace of the matrix square root. A nonscalar $Y$ in \eqref{eq:cs} requires control of a weighted trace, which is why this proof does not settle the general case.

\secx{Comparison with simulation bounds}\label{sec:comparison}
A measurement is projectively simulable if it is a mixture of projective measurements with classical relabeling. By linearity its success cannot exceed $R$. Two ways of introducing noise give different guarantees.

\pa{Depolarization}
Suppose every POVM $M$ becomes projectively simulable after replacing each effect by
\[
 \Phi_v(M_i)=v M_i+(1-v)\frac{\tr M_i}{d}\I.
\]
Since $(\tr M_i)\I\succeq M_i$, this implies $\eta_d\ge v+(1-v)/d$. Taking $v=1/d$ from \cite[Lemma~1]{proj} gives $(2d-1)/d^2$. The dimension-independent visibility $v=0.02$ of \cite{ko} gives $0.02+0.98/d$, retaining even the contribution of the noise. Both estimates are below \eqref{eq:main} for $d\ge3$. Theorem~\ref{th:main} places no such restriction on the form of the added noise.

\pa{The sharp qubit benchmark}
The known qubit threshold $v=\sqrt{2/3}$ \cite[Lemma~2]{hirsch} gives $\eta_2\ge(1+v)/2$. To pass from four rank-one outcomes to all finite POVMs, refine the effects to rank one. More than four nonzero qubit effects are linearly dependent over the reals. Perturb their weights along a dependence to the two endpoints of the nonnegative interval. This expresses the measurement as a mixture of measurements with fewer outcomes. Iterate and split effects if needed to reach four. Merging the refinements preserves simulability, and compactness permits the limiting visibility.

Equality follows from four equiprobable pure qubit states at the vertices of a regular tetrahedron. They satisfy $\sum_i\rho_i=2\I$ and $\tr(\rho_i\rho_j)=1/3$ for distinct labels. The POVM $\rho_i/2$ and dual $Y=\I/4$ give $P=1/2$. A projective measurement can use at most two labels. For a pair $i,j$ the eigenvalues of $\rho_i-\rho_j$ are $\pm\sqrt{2/3}$, so $R=(1+v)/4$. Thus
\[
 \eta_2=\frac{1+\sqrt{2/3}}{2}=0.908248\ldots .
\]
This agrees with the qubit value in \cite[Table~II]{cobucci}. In dimension one $\eta_1=1$.

The table compares lower bounds on $\eta_d$ from two sampling laws, rounded to four decimal places. The first row retains the exact polynomial $Z$ in Section~3. The second uses Proposition~\ref{prop:op} in Section~\ref{sec:full}.
\begin{center}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
Dimension $d$ & 2 & 3 & 4 & 5 & 6 & 16\\
\midrule
Weight $\det(\I+6G)$ & $0.8524$ & $0.7946$ & $0.7661$ & $0.7503$ & $0.7403$ & $0.7114$\\
Weight $\det G$ & $0.8819$ & $0.8182$ & $0.7773$ & $0.7484$ & $0.7266$ & $0.6363$\\
\bottomrule
\end{tabular}
\end{center}
\pa{Arbitrary added noise}
For every POVM $M$ there is a projectively simulable $N$ with $N_i\succeq\eta_d M_i$ for all $i$. Indeed take the compact convex hull of projective tuples and subtract the positive semidefinite cone in each coordinate. The resulting set is closed. A strict separator of $\eta_d M$ from this set would have positive semidefinite coefficients $A_i$, since its supremum on the set must be finite. It would give $R(A)<\eta_d\sum_i\tr(A_iM_i)\le\eta_d P(A)$, a contradiction. Thus $N$ can be written as $\eta_d M+(1-\eta_d)M'$ for some POVM $M'$ when $\eta_d<1$. This is the operational link with generalized robustness \cite{ob,ko}. The same $N$ works for every ensemble once $M$ is fixed.

\secx{Upper bounds in dimensions three and four}\label{sec:small}
For a fixed measurement $M$, let $\widetilde v^*(M)$ be the largest $v\in[0,1]$ for which $vM+(1-v)M'$ is projectively simulable for some POVM $M'$, as in \cite[Eq.~(F2)]{cobucci}. Section~\ref{sec:comparison} shows $\widetilde v^*(M)\ge\eta_d$. Conversely, applying such a simulation to an optimal POVM for each ensemble yields
\[
 \eta_d=\inf_M \widetilde v^*(M) .
\]
Thus even one measurement can give an upper bound on $\eta_d$. Table~II of \cite{cobucci} reports numerical upper estimates $0.8621$ for the Hesse measurement in dimension three and $0.8681$ for a measurement found by search in dimension four. The flagged Hesse example has a separate entry of $0.8704$. These are rounded values from the semidefinite program in \cite[Eq.~(F5)]{cobucci}. We give direct bounds from the two Hesse examples to distinguish the analytic conclusions from the numerical comparison.

\pa{The Hesse ensemble}
Let $\omega=e^{2\pi\mathrm i/3}$. Take the nine vectors $u_{a,j}$ obtained by shifting $(0,1,-\omega^j)^{\mathsf T}/\sqrt2$ cyclically by $a$ positions, $a,j\in\{0,1,2\}$. Use their projectors as unnormalized payoffs. They sum to $3\I$, so $P=3$ by dividing these effects by three and taking $Y=\I$. All distinct pairs have squared overlap $1/4$. Every triple has squared determinant $0$ or $3/8$. Indeed equal shifts give a zero row. With exactly two equal shifts, expansion gives a difference of two distinct cube roots divided by $\sqrt8$ up to phase. With all shifts different the determinant is $\pm(1-\omega^{j_1+j_2+j_3})/\sqrt8$.

For $m=3,4$ select $m$ distinct Hesse labels. As in Section~4, padding with a zero coordinate for $m=4$, the optimal projective payoff on the selected labels is the maximum of $x=(\tr\sqrt B)^2$ for $B=\sum_i p_i u_i u_i^*$, where $p_i\ge0$ sum to one. These $p_i$ are squared variational weights. Each selected label needs just one orthogonal direction, along its projected signal. For $m=4$ the fourth coordinate allows this choice in the enlarged space. Write $e_j(B)$ for the elementary symmetric functions of the three eigenvalues. By expansion, Cauchy--Binet and Maclaurin's inequalities,
\[
 (x-1)^2=4e_2(B)+8\sqrt{x e_3(B)},\qquad
 e_2(B)\le c_m=\frac{3\binom m2}{4m^2},\quad
 e_3(B)\le b_m=\frac{3\binom m3}{8m^3}.
\]
Let $A_m$ be the unique root above one of $(x-1)^2=4c_m+8\sqrt{x b_m}$. The left side minus the right side is strictly convex, negative at one and eventually positive. Thus $x\le A_m$. Take equal weights on the first $m$ vectors of $u_{0,0},u_{0,1},u_{1,0},u_{1,1}$. Every triple has nonzero determinant, giving equality. Hence $\eta_3\le A_3/3=0.8620856\ldots$.

Cobucci et al.~\cite{cobucci} report that their qutrit search under depolarization typically reached either a local optimum or the Hesse measurement. Their worst-case noise search also identified Hesse as optimal numerically. This supports the conjecture $\eta_3=A_3/3$. The calculation above proves attainment for the Hesse ensemble only.

\pa{A fourth coordinate}
Embed the nine payoffs in $\C^4$ and append $w|4\rangle\langle4|$ on the orthogonal coordinate with $w=A_4-A_3>0$. Now $P=3+w$ by the direct sum strategy and dual. A projective strategy using the extra label can use at most three Hesse labels and earns at most $A_3+w$. Indeed retain one direction per Hesse label, padding to three labels with zero weights if needed. The variational bound is unchanged for three orthonormal directions in $\C^4$ since appending a zero row leaves singular values unchanged. Omitting the extra label gives at most $A_4$. Both are attained, so
\[
 \eta_4\le\frac{A_4}{3+A_4-A_3}=0.8704349\ldots .
\]

\secx{An operator bound for determinant sampling}\label{sec:full}
The logarithmic argument of Section~\ref{sec:flat} gives a trace bound. To treat a nonscalar dual optimum we bound the expectation in each direction. We use the full determinant density $\det G/\E\det G$. The argument applies to any distribution of unit vectors with $\E vv^*=\I/d$.

\begin{prop}\label{prop:op}
For $q=1/\sqrt{d+1}$ and $c_d=(1+q)/\sqrt{1+2q+dq^2}$,
\[
 \E_\nu\sqrt G\succeq c_d\I,\qquad \eta_d\ge c_d^2 .
\]
In particular $\E_\nu\sqrt G\succeq (8/(3\pi))\I$ for $1\le d\le6$.
\end{prop}
\begin{proof}
The case $d=1$ is immediate. Let $d\ge2$. The conditional density $f_S$ in Section~\ref{sec:flat} is one on singletons, so $\E_\nu G=\I$. We next prove
\[
 \E_\nu G^{-1}\preceq d\I,\qquad
 \E_\nu G^2\preceq\frac{2d}{d+1}\I .
\]
Under $\nu$ the matrix $G$ is invertible almost surely. In the original law, singular samples have positive semidefinite adjugates. Thus $\E_\nu G^{-1}\preceq\E[\operatorname{adj}G]/\E\det G$. For a unit vector $z$, the expected determinant of the compression to $z^\perp$ is $d(d-1)!/d^{d-1}$ by summing the $d$ minors of size $d-1$ as in Section~3. Dividing by $d!/d^d$ proves the first bound.

For the second bound take $s\to\infty$ in Lemma~\ref{lem:mom}. The degree-$d$ terms of the numerator and denominator in \eqref{eq:tilt} give the full determinant law. Since $\delta_s\to(d-1)/(d(d+1))$, the second moment bound tends to $2d/(d+1)$.

For a fixed unit $z$, use the averaged spectral probability measure defined by $\langle h(x)\rangle=z^*\E_\nu h(G)z$. H\"older's inequality gives
\[
 (1+q)^3=\langle x+q\rangle^3
 \le\langle\sqrt x\rangle^2\left\langle\frac{(x+q)^3}{x}\right\rangle .
\]
The last factor is at most $2d/(d+1)+3q+3q^2+dq^3=(1+q)(1+2q+dq^2)$. This proves the operator estimate. Averaging \eqref{eq:cs} as after Lemma~\ref{lem:mom} gives the payoff bound. Finally $c_d^2=(1+(d-1)/(1+\sqrt{d+1})^2)^{-1}$ decreases with $d$, and $c_6^2=0.726649\ldots>64/(9\pi^2)$.
\end{proof}
\noindent In particular $9/11\le\eta_3\le A_3/3$. Among the dimensions $d\ge3$ in the table, $c_d^2$ improves on Section~3 for $d=3,4$. At $d=5$ the regularized estimate is already stronger.

\pa{What would close the gap}
The universal bounds differ by about $2.55$ percentage points. Theorem~\ref{th:flat} closes the gap for scalar dual optima. For arbitrary ensembles \eqref{eq:cs} would give $\eta_*=64/(9\pi^2)$ if $\E_\nu\sqrt G\succeq(8/(3\pi))\I$ in all dimensions. Proposition~\ref{prop:op} proves this through dimension six. At $d=7$ its coefficient drops below $8/(3\pi)$.

Let $R_t=(\I+tG)^{-1}$ and $a(t)=tZ'(t)/(dZ(t))$. By scalar integration on each eigenspace,
\[
 \E_\nu\sqrt G=\frac1\pi\int_0^\infty(\I-\E_\nu R_t)t^{-3/2}\,dt,\qquad
 \frac1\pi\int_0^\infty a(t)t^{-3/2}\,dt\ge\frac8{3\pi},
\]
where the inequality is from Section~\ref{sec:flat}. This suggests comparing the integrands.

\secx{A question about resolvents}\label{sec:question}
For every unit-vector law with $\E vv^*=\I/d$ and every $t>0$, do we have
\begin{equation}
 \E_\nu R_t\ \preceq\ \E_t R_t=(1-a(t))\I\;?\label{eq:question}
\end{equation}
The equality follows from Lemma~\ref{lem:mom}. With $D_t=\det G/\det(\I+tG)$ we have $\E_\nu R_t=\E_t[D_t R_t]/\E_t D_t$. The question is therefore whether $\operatorname{Cov}_t(D_t,z^*R_tz)\le0$ for every unit $z$.

A positive answer would close the gap by the integrals in Section~\ref{sec:full}.

\pa{Dimension two}
Put $D=\det G$, $H=z^*\operatorname{adj}(\I+tG)z=1+2t-tz^*Gz$. Since $\E_\nu G=\E G=\I$, we have $\E[HD]=\E H\,\E D$. Under the density $H/\E H$, the mean of $D$ is therefore unchanged. Jensen's inequality for the concave function $x/(1+2t+t^2x)$ gives
\[
 z^*\E_\nu R_t z=\frac{\E[HD/(1+2t+t^2D)]}{\E D}
 \le \frac{\E H}{1+2t+t^2\E D}=z^*\E_t R_t z .
\]
Dimension one gives equality. The pointwise comparison remains open here for $d\ge3$.

\pa{Checks and provenance}
The programs check both sampling laws, the Hesse examples, the Gaussian formula and Appendices~\ref{sec:deletion} and~\ref{sec:cost}. Tests on 53 frames at four scales do not settle \eqref{eq:question}.

Ryan Werner Bastek directed this investigation. OpenAI's ChatGPT assisted extensively with derivations, checks, literature review, code and drafting. The column estimate arose in work on two-basis prediction \cite{pred}. Anthropic's Claude Opus 5.6 reviewed drafts and suggested the separate paper, sharper second moment in Section~3 and the resolvent question.

\appendix
\renewcommand{\thesection}{\Alph{section}}
\renewcommand{\secx}[1]{\clearpage\section{#1}}
\secx{Deleting a redundant outcome}\label{sec:deletion}
In both appendices $k$ denotes the system dimension and $d\ge k$ the number of rank-one effects. A $k$-by-$d$ matrix $E$ with $EE^*=\I_k$ is a Parseval frame. Call it projective if its nonzero columns form an orthonormal basis. Put $C_k=\sqrt{k+1}/(\sqrt{k+1}+2)$.

\begin{lem}[Column deletion]\label{lem:delete}
For any positive semidefinite matrices $A_1,\ldots,A_d$ on $\C^k$ and $C\ge C_k$,
\begin{equation}
 \max_{EE^*=\I_k}\ \sum_i\frac{E_i^* A_i E_i}{1+C(1-\|E_i\|^2)}
 =\max_{V\ {\rm projective}}\ \sum_i V_i^*A_iV_i .\label{eq:delete}
\end{equation}
\end{lem}
\begin{proof}
Write $J(E)$ for the objective on the left. Among maximizers take one with fewest nonzero columns. Set $r_i=\|E_i\|^2$, $p_i=1-r_i$, $b_i=A_i^{1/2}E_i/(1+Cp_i)$ and $t_i=\|b_i\|^2$. Completing a square gives, for any frame $F$,
\[
 J(F)\ge\sum_i\big[2\Re b_i^* A_i^{1/2} F_i-(1+C-C\|F_i\|^2)t_i\big],
\]
with termwise equality at $E$. Thus $E$ maximizes this quadratic with the $b_i$ fixed. The constraint $EE^*=\I_k$ has surjective differential, since $\dot E=DE/2$ gives derivative $D$ for any Hermitian $D$. A Hermitian multiplier $\Lambda$ therefore satisfies
\begin{equation}
 \Lambda E_i=A_i^{1/2}b_i+Ct_i E_i,\qquad E_i^*\Lambda E_i=(1+C)t_i.\label{eq:station}
\end{equation}

Suppose $\mathcal F=\{i:0<r_i<1\}$ is nonempty. For $i\in\mathcal F$ let $s_i=\sqrt{p_i}$ and $h_i=1/[s_i(1+s_i)]$. Set $E_i'=0$ and send each remaining column to
\[
 E'_j=(\I-E_iE_i^*)^{-1/2}E_j=E_j+h_i E_i E_i^*E_j .
\]
This restores the frame identity. By minimal support $\Delta_i=J(E')-J(E)<0$. The deleted term costs exactly $(1+Cp_i)t_i$. For the surviving terms the linear part of the quadratic bound, including the derivative of $Ct_j\|F_j\|^2$, is $2h_i p_i(1+C)t_i$ by \eqref{eq:station} and $\sum_{j\ne i}E_j E_j^*=\I-E_iE_i^*$. Thus
\[
 \Delta_i\ge 2h_i p_i(1+C)t_i+Ch_i^2r_i\sum_{j\ne i}t_j|E_i^*E_j|^2-(1+Cp_i)t_i .
\]
Using $\sum_{j\ne i}|E_i^*E_j|^2=r_i p_i$ yields
\begin{equation}
 \frac{(1+s_i)^2}{r_i}\Delta_i\ge (2Cs_i+C-1)t_i+
 \frac{C}{p_i}\sum_{j\ne i}|E_i^*E_j|^2(t_j-t_i).\label{eq:delta}
\end{equation}
Only fractional columns interact, since norm-one columns are orthogonal to all others. If $t_i=0$ the right side is nonnegative, so each fractional $t_i>0$. At $C=1$ the smallest such $t_i$ suffices.

For the stated constant, multiply by $p_i/t_i$ and sum over $\mathcal F$. The double sum is nonnegative by pairing $t_j/t_i+t_i/t_j-2\ge0$. Write $m=|\mathcal F|$ and $P=\sum_{\mathcal F}p_i$. Since $\sum_i r_i=k$, $P$ is a positive integer and $m-P\le k$, hence $P/m\ge1/(k+1)$. Jensen's inequality gives $\sum_{\mathcal F}p_i^{3/2}\ge P\sqrt{P/m}$. The summed right side is at least $P(2C/\sqrt{k+1}+C-1)\ge0$, a contradiction. Thus all squared norms are zero or one, proving the lemma.
\end{proof}

\secx{What the deletion lemma gives for a fixed measurement}\label{sec:cost}
Theorem~\ref{th:main} gives one common fraction for all effects. Lemma~\ref{lem:delete} gives a complementary estimate that improves as an effect approaches a rank-one projection. The two estimates need not use the same mixture.

\begin{prop}[Effect domination]\label{pr:sim}
For every rank-one POVM $(E_iE_i^*)$ on $\C^k$, there is a finite mixture of projective frames $V$ with the same label set such that
\begin{equation}
 N_i=\E[V_iV_i^*]\succeq \frac{E_iE_i^*}{1+C_k(1-\|E_i\|^2)}
 \qquad\text{for every }i .\label{eq:dom}
\end{equation}
Equivalently, one can assign nonnegative random weights $b_i$, zero on absent labels, such that $\E[b_i V_i]=E_i$ and $\E b_i^2\le1+C_k(1-\|E_i\|^2)$.
\end{prop}
\begin{proof}
In the real vector space of tuples of Hermitian matrices, take the convex hull of the tuples from projective frames and subtract the cone of positive semidefinite tuples. This set is closed since the hull is compact. If the tuple on the right of \eqref{eq:dom} lay outside, a strictly separating linear functional bounded above on the set would have positive semidefinite coefficients $A_i$. This contradicts \eqref{eq:delete}. The convex hull consists of finite mixtures.

For the weights initially take $b_i=V_i^* N_i^+ E_i$ with the Moore--Penrose inverse. The range inclusion from \eqref{eq:dom} gives the desired mean. Also $\E|b_i|^2=E_i^*N_i^+E_i\le1+C_k(1-\|E_i\|^2)$ by conjugating \eqref{eq:dom} with $(N_i^+)^{1/2}$. Absorb the phase of $b_i$ into $V_i$. Conversely the two moment conditions imply \eqref{eq:dom} by Cauchy--Schwarz.
\end{proof}

\pa{Discrimination consequence}
Refining a POVM into rank-one effects and merging labels after \eqref{eq:dom} yields
\[
 R(A)\ge \frac{1}{1+C_k}P(A)>\frac12 P(A)
\]
in dimension $k$. This simpler bound was the starting point for the question in Section~1. Theorem~\ref{th:main} improves the uniform fraction. Equation~\eqref{eq:dom} also controls the cost of individual columns, which is useful when two prediction measurements must be handled together \cite{pred}.

\pa{No smaller dimension-independent coefficient}
Take the $k+1$ columns of a Parseval simplex with Gram matrix $\I-\mathbf1\mathbf1^*/(k+1)$, and test \eqref{eq:delete} with $A_i=E_i E_i^*$. Their squared norms are $r=k/(k+1)$. Any $k$ selected columns form a matrix $W$ with $|W|$ of constant diagonal $b=(k-1+1/\sqrt{k+1})/k$. For any orthonormal guesses $v_i$, Cauchy--Schwarz in the polar decomposition bounds $|v_i^*W_i|^2$ by $b\,v_i^*(WW^*)^{1/2}v_i$. The sum is at most $kb^2$, attained by the polar factor. Thus $(k+1)r^2/(1+C/(k+1))\le kb^2$ requires
\[
 C\ge\frac{k^3}{(k-1+1/\sqrt{k+1})^2}-k-1
 =1-\frac{2}{\sqrt k}+O(k^{-1}).
\]
The sufficient $C_k$ has the same expansion to this order. Thus $1$ is the best uniform coefficient in the moment estimate. This does not establish sharpness of the discrimination ratio.

\end{document}